\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,65,88}
\hypersetup{pdftitle={The degree threshold for Hadamard critical exponents at large girth},
pdfauthor={},pdfsubject={Positivity of entrywise powers on sparse matrices},
colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\CE}{CE}
\DeclareMathOperator{\og}{og}
\DeclareMathOperator{\gth}{girth}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Po}{\mathcal P}
\newcommand{\Fo}{F_{\mathrm{o}}}
\newcommand{\Fg}{F_{\mathrm{g}}}

\newcommand{\C}{\mathbb C}
\newcommand{\1}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\trans}{^{\mathsf T}}
\title{\bfseries The degree threshold for Hadamard critical exponents at large girth}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The least maximum degree at which a Hadamard critical exponent
can stay bounded away from one as the girth tends to infinity is
\(75\). The same threshold holds for odd girth. This determines when
the two limiting suprema in Fang's comparison question first exceed
one. Their equality beyond the transition remains open.

In detail, all real entrywise powers \(p\ge1\) preserve positive
semidefiniteness of entrywise nonnegative matrices supported on graphs
of maximum degree at most \(74\) and odd girth greater than
\(2\,000\,001\). For normalized inputs we give a lower bound for the
smallest eigenvalue after powering, sharp up to absolute factors as a
function of the power and the largest edge weight. We refine Fang's
finite-tree averaging and prove a logarithmic inequality on each
vertex star. In the other direction, for every prescribed girth there
is a simple \(75\)-regular graph with a single positive semidefinite
input that fails at every power \(1<p\le 1+1/2500\). We obtain these
graphs as lifts of a weighted multigraph on four vertices.
\end{abstract}

\section[The transition]{The transition at degree 75}\label{sec:intro}

For a finite simple graph \(G\), let \(\Po(G)\) be the cone of real
symmetric positive semidefinite matrices with nonnegative entries
indexed by \(V(G)\), with \(a_{ij}=0\) whenever \(i\ne j\) and
\(ij\notin E(G)\). A permitted entry may vanish. For \(p>0\) put
\(A^{\circ p}=(a_{ij}^p)\), including \(0^p=0\). We use the
critical exponent
\[
 \CE(G)=\inf\{a\ge0:\ A^{\circ p}\succeq0
              \text{ for all } A\in\Po(G) \text{ and } p>a\}.
\]
The definition concerns a half-line of powers. Positivity at a single
power has a different character, as every positive integer works on
every graph by the Schur product theorem \cite{Schur}.

Let \(\Delta(G)\) denote the maximum degree. The girth \(\gth(G)\)
and odd girth \(\og(G)\) are the minimum lengths of a cycle and of an
odd cycle, respectively, with the minimum of the empty set interpreted
as infinity. For an integer \(D\ge0\) define
\begin{align*}
 \Fo(D)&=\lim_{h\to\infty}
  \sup\{\CE(G):\Delta(G)\le D,\ \og(G)\ge h\},\\
 \Fg(D)&=\lim_{h\to\infty}
  \sup\{\CE(G):\Delta(G)\le D,\ \gth(G)\ge h\}.
\end{align*}
The suprema decrease weakly in \(h\) and are at most two for
\(h\ge4\), as recalled in Section~\ref{sec:background}. In particular
the limits exist. They are nondecreasing in \(D\) and
\(\Fg(D)\le\Fo(D)\).

\begin{theorem}\label{thm:main}
The two limits satisfy
\[
 \begin{aligned}
 \Fo(D)=\Fg(D)&=0 &&(0\le D\le1),\\
 \Fo(D)=\Fg(D)&=1 &&(2\le D\le74),\\
 \Fo(D)\ge\Fg(D)&>1+1/2500 &&(D\ge75).
 \end{aligned}
\]
More precisely, the following statements hold at finite girth.
\begin{enumerate}
\item If \(\Delta(G)\le74\) and \(\og(G)>2\,000\,001\), then
\(A^{\circ p}\in\Po(G)\) for every \(A\in\Po(G)\) and every real
\(p\ge1\).
\item For each integer \(h\ge3\) there is a connected simple
\(75\)-regular graph \(G\) of girth at least \(h\) and a matrix
\(A\in\Po(G)\) with diagonal one such that \(A^{\circ p}\) has a
negative eigenvalue for every \(1<p\le1+1/2500\). The interval can
be enlarged by an absolute amount at its right endpoint.
\end{enumerate}
\end{theorem}

Fang \cite[\S7]{FangOdd} asks whether the ordinary and odd girth
limits agree at every fixed degree. The theorem answers this question
through \(D=74\), and shows that the two transitions away from one
coincide. For \(D\ge75\) it gives a common lower bound. In particular,
it leaves open the comparison of the actual values at \(D=75\).

\subsection{A quantitative version}

For a symmetric matrix \(W\) with nonnegative entries and zero diagonal,
write \(G_W\) for the graph of its positive edges. The condition
\(I+W\succeq0\) implies that \(m=\max_{i,j} w_{ij}\le1\).
Write
\[
 H(v)=v(1+\log(1/v)) \quad(0<v\le1),\qquad H(0)=0.
\]
All logarithms are natural. Define the function
\[
 B(p,m)=\min\{1,\ p(1-m),\ (p-1)H(1-m)\}.
\]

\begin{theorem}\label{thm:quant}
Suppose \(I+W\succeq0\), \(\Delta(G_W)\le74\) and
\(\og(G_W)>2\,000\,001\). For \(p\ge1\),
\begin{equation}\label{eq:twosided}
 \lambda_{\min}(I+W^{\circ p})\ \ge\
 \frac{10^{-11}}{2}\,B(p,m).
\end{equation}
For each \(1/\sqrt2\le m<1\) there is a single such matrix on a
three-vertex path with largest edge weight \(m\) for which
\[
 \lambda_{\min}(I+W^{\circ p})\le B(p,m)\qquad(p\ge1).
\]
\end{theorem}

Thus a path describes, to within a constant factor, the worst
possible simultaneous dependence on \(p\) and \(m\) near a unit
edge. This dependence has distinct regimes. At fixed \(m<1\) one
sees linear growth just above one. When \(m\) tends to one at fixed
\(p>1\), the scale is \(p(1-m)\). The logarithm in the third term
is needed to compare these regimes uniformly. The large value of the
girth bound and the small constant in \eqref{eq:twosided} are
convenient choices for the proof.

\subsection{Why the endpoint is delicate}

On bipartite supports a sign change turns \(I+W\) into \(I-W\).
The norm bound on \(W\) then passes directly to all powers \(p\ge1\).
For large odd girth this sign change is available on each small ball.
One has to combine those local constraints while retaining control of
global eigenvectors. A further difficulty is that an edge of weight
nearly one leaves very little freedom in a positive semidefinite
input. A fixed additive error from truncating a tree can be much
larger than the available margin at such an edge.

The argument below separates the local and global issues. At a
singular normalized input a vector \(z\) with \(Wz=-z\) satisfies
\[
 \sum_{i,j} z_i z_j w_{ij}\,\frac{\theta_i+\theta_j}{2}
       =-\sum_i \theta_i z_i^2
\]
for any choice of the numbers \(\theta_i\). We use this freedom to
estimate the derivative with entries \(w_{ij}\log w_{ij}\).
The choice of \(\theta_i\) uses a representation obtained by changing
the diagonal by an amount proportional to the slack at vertex \(i\).
This reduces the derivative estimate to a scalar inequality for
at most \(74\) variables. Its remainder is of the same logarithmic
order as the error produced by changing the diagonal. Integrating a
normalized least eigenvalue then gives Theorem~\ref{thm:quant}.

The reverse example uses two groups of fibers. A vector of opposite
signs on the two groups has the desired derivative if the small edges
within groups lose enough total weight under powering. At the same
time the norm on the covering tree must lie below the magnitude of
the negative eigenvalue corresponding to that vector. These two
strict inequalities are verified at degree \(75\) with rational
weights. The random lift theorem of Bordenave and Collins
\cite[Theorem 2]{BC} passes the second inequality to the new
eigenvalues, and a short cycle count ensures that powering acts on
individual edges.

\section[Background]{Context and elementary reductions}\label{sec:background}

\subsection{Powers and sparsity}

FitzGerald and Horn \cite{FH} determined the powers preserving
positivity on all entrywise nonnegative positive semidefinite
matrices of a fixed order \(r\ge3\). The positive integers and the
interval \([r-2,\infty)\) give exactly those powers. For related
questions about monotonicity, convexity, rank restrictions and
fixed-dimension positivity preservers see
\cite{Hiai,GKRpower,GKRrank,BGKP1,KT,Jain}. The role of strict
positivity and quantitative lower bounds also occurs in work on
Schur products and polynomial preservers \cite{Khare,BGKP2}.
Here the order is unbounded, and sparsity restricts the possible
correlations.

The study of entrywise functions on sparse cones includes
\cite{GR,GKRsparse}. Guillot, Khare and Rajaratnam developed the
critical exponent of a graph in \cite{GKRgraph,GKRsurvey}, obtaining
in particular results for chordal and bipartite graphs. For the
bipartite result see \cite[Theorem 4.10]{GKRgraph} together with
\cite{GKRcorr}. The nonnegative case needed here has a short proof
given below. Cycles of length at least four also have exponent one.
Long cycles considered separately therefore do not explain how
large girth can coexist with an exponent strictly above one.

Bouthat and Guillot \cite[Theorem 4.1]{BG} showed that the supremum
over connected triangle-free graphs is two. Fang's two papers
\cite{FangGirth,FangOdd} quantify the approach to two under
simultaneous restrictions on degree and girth. For orientation, set
\(L_D=\log D\) and \(b=4\log 2\). Fang's ordinary girth theorem
\cite[Theorem 1.1]{FangGirth} gives, in the limit of large degree,
\[
 2-\Fg(D)=\frac b{L_D}
   +\frac{b(\log L_D+1-\log b)}{L_D^2}+o(L_D^{-2}).
\]
The odd girth theorem \cite[Theorem 1.1]{FangOdd} gives
\[
 2-\Fo(D)=\frac b{L_D}
   +\frac{b\log L_D}{L_D^2}+O(L_D^{-2}).
\]
The first formula follows by taking the girth restriction sufficiently
large at each \(D\) in the joint asymptotic, as explained below.
Using \(p\ge a\) instead of \(p>a\) in the definition of the
infimum yields the same exponent, since any admissible open
half-line contains all closed half-lines with larger endpoint.
These estimates concern the other end of the possible interval of
critical exponents. The proof here takes the derivative at the
identity power and must keep numerical information at bounded degree.

To justify the passage to the first displayed limit, let \(M(D,h)\)
denote the ordinary girth supremum at restriction \(h\). For each
\(D\ge3\) choose \(h_D\ge D\) so large that
\[
 0\le M(D,h_D)-\Fg(D)\le L_D^{-3}.
\]
Then \(h_D/\sqrt{L_D}\to\infty\), and the difference between the two
quantities is absorbed in the indicated remainder. This passage
requires no uniform rate for \(M(D,h)\to\Fg(D)\).

\subsection{Normalizing an input}

If \(a_{ii}=0\) then \(a_{ij}^2\le a_{ii}a_{jj}\) forces its entire
row and column to vanish. After deleting such indices, put
\(D_A=\diag(\sqrt{a_{ii}})\) and
\(I+W=D_A^{-1}AD_A^{-1}\). Then
\begin{equation}\label{eq:cong}
 A^{\circ p}=D_A^p(I+W^{\circ p})D_A^p.
\end{equation}
Each entry of \(W\) is between zero and one by the same minor
inequality. Deleting vertices and edges can only improve the degree
and girth bounds. We always work on the positive support \(G_W\)
after normalization, in particular when dividing by an edge weight.

If \(G_W\) is triangle-free and \(w_{ij}=1\), take a Gram
representation of \(I+W\). Its unit vectors at \(i,j\) have inner
product one, so they agree. Any other positive neighbor of either
vertex would be a neighbor of both, creating a triangle. Such an
edge is therefore an isolated component. Its matrix block is the
two-by-two all-ones matrix for every positive power. This observation
will also apply to normalized inputs formed along a path of powers.

For a disjoint union the exponent is the maximum of the component
exponents by the block diagonal form. Subgraph inclusion gives the
corresponding weak inequality of exponents by extension by zeros.
In particular any graph containing the three-vertex path \(P_3\) as
a subgraph has exponent at least one. Indeed, the matrix
\[
 A_*=\begin{pmatrix}
 1&1/\sqrt2&0\\
 1/\sqrt2&1&1/\sqrt2\\
 0&1/\sqrt2&1
 \end{pmatrix}
\]
is positive semidefinite. Eliminating its endpoints gives the
middle pivot zero, while for its \(p\)-th power this pivot is
\(1-2^{1-p}<0\) for \(0<p<1\). The ends can be adjacent in the
ambient graph since a permitted entry may be zero.

\subsection{Two comparisons from a single row and a global sign}

On a triangle-free graph the neighbors of each vertex \(i\) are
independent. The principal block on \(i\) and these neighbors has
identity matrix on the neighbors. Its Schur complement gives
\begin{equation}\label{eq:star}
 \sum_{j\sim i}w_{ij}^2\le1.
\end{equation}
Consequently the row sums of \(W^{\circ p}\) are at most one when
\(p\ge2\), so \(I+W^{\circ p}\succeq0\) by diagonal dominance.
This is the star estimate of \cite[Lemma 4.4]{BG}. It makes no use
of larger neighborhoods. At \(1<p<2\) the row sum can exceed one
even for \(A_*\).

If \(G_W\) is bipartite, conjugation by the diagonal sign matrix of
a bipartition gives \(I-W\succeq0\). For any real vector \(z\) and
\(p\ge1\),
\[
 |z\trans W^{\circ p}z|\le |z|\trans W |z|\le \|z\|_2^2.
\]
Here \(|z|\) denotes coordinatewise absolute value. This proves
preservation on the whole half-line. In particular \(P_3\) has
exponent exactly one. If the maximum degree is at most one, each
component consists of at most two vertices. The minor inequality
then suffices for every positive power, giving exponent zero. This
settles the lower baseline and the first line of
Theorem~\ref{thm:main}.

\section[Finite trees]{Edge parameters from finite trees}
\label{sec:tree}

For a graph of large odd girth, the sign argument is available on
balls that can contain many even cycles. We pass from a ball to its
tree of walks without immediate reversals. Such trees also enter
spectral estimates for unraveled balls \cite{Jiang,WZ} and the study
of universal covers \cite{AFH,ABS,BGM}. We use finite Schur
complements as in Fang \cite[Lemma 2.1]{FangOdd}. Two details matter
at the endpoint. We keep singular inputs, and in one of the averages
we omit the first step of the recursion. This yields an error
proportional to the entire slack \(1-\max_j r_{ij}\), even at
vertices where this number tends to zero.

Write
\[
 f(x)=\sqrt{x(1+x)}\quad(x\ge0),\qquad
 x(v)=\frac{\sqrt{1+4v^2}-1}{2}\quad(v\ge0)
\]
for inverse functions. The identity \(v^2=x(v)(1+x(v))\) will
also occur on the covering tree of the lower-bound example.

\begin{proposition}\label{prop:repr}
Let \(I+W\succeq0\), where \(W\) is symmetric, has zero diagonal
and has entries in \([0,1)\). Suppose \(G_W\) has no isolated
vertices and \(\og(G_W)>2n+1\) for an integer \(n\ge3\). Put
\(\kappa=4/n\). There exist numbers \(0<\delta_i\le1\),
\(d_i=1+\kappa\delta_i\), \(y_i>0\) and symmetric positive
parameters \(x_{ij}=x_{ji}\) on the edges with
\begin{align}
 w_{ij}&=\sqrt{y_i y_j}\,f(x_{ij}),&
 y_i\Big(1+\sum_{j\sim i} x_{ij}\Big)&=d_i,\label{eq:repr}\\
 y_i&\ge\kappa\delta_i,&
 d_i-y_i\max_{j\sim i}x_{ij}&\ge\delta_i,\label{eq:slack}\\
 \delta_i&\ge \frac{1-\max_{j\sim i}w_{ij}^2}{n}.
 \label{eq:slack2}
\end{align}
\end{proposition}

Observe that no maximum degree enters the proposition. The
symmetric edge parameters in \eqref{eq:repr} will allow one and the
same scalar function of \(x_{ij}\) to be charged to the two
endpoints. The second inequality in \eqref{eq:slack} keeps track of
the row after its largest such parameter has been removed.

\subsection{A directed recursion}

For a directed edge from \(i\) to \(j\) put
\begin{equation}\label{eq:rec}
 r_{ij}^{(0)}=0,\qquad
 r_{ij}^{(h+1)}=
 \frac{w_{ij}^2}
 {1-\sum_{k\sim j,\ k\ne i}r_{jk}^{(h)}}\quad(0\le h<n).
\end{equation}
Here the numerator belongs to the edge, while the denominator is
computed at the terminal vertex \(j\) with the predecessor \(i\)
excluded.

\begin{lemma}\label{lem:rows}
All denominators in \eqref{eq:rec} are positive. Each sequence
\(r_{ij}^{(h)}\) is nondecreasing, and
\[
 \sum_{j\sim i}r_{ij}^{(h)}\le1 \qquad (0\le h\le n).
\]
\end{lemma}

\begin{proof}
First replace \(W\) by \(\rho W\), \(0<\rho<1\), so that
\(I+\rho W\succeq(1-\rho)I\). For a fixed \(i\) let \(B\)
be the induced ball of radius \(n\) about \(i\). Distance parity
gives a bipartition. Indeed, an edge with endpoints of the same
parity, together with two shortest paths to \(i\), gives an odd
closed walk of length at most \(2n+1\). Splitting at repeated
vertices gives an odd cycle no longer than the walk, a contradiction.
A diagonal sign change thus gives
\(I-\rho W[B]\succeq (1-\rho)I\).

For \(h\le n\), form a rooted tree with vertices the walks of
length at most \(h\) starting at \(i\) and having no consecutive
steps that are reverses of one another. Join each nonempty walk to
the walk obtained by removing its last step. The map \(\pi\)
sending a walk to its endpoint has image in \(B\). Let \(U\)
be the weighted tree adjacency with weights inherited from \(W\).
The edges over any one edge \(jk\) of \(B\) form a matching between
\(\pi^{-1}(j)\) and \(\pi^{-1}(k)\). Indeed, a walk ending at
\(j\) can have \(k\) as predecessor or as an allowed next step, and
these possibilities are mutually exclusive.

For a vector \(a\) on this tree let
\(b_j=(\sum_{\pi(v)=j}|a_v|^2)^{1/2}\). Then
\(\|b\|_2=\|a\|_2\), and Cauchy--Schwarz on each matching gives
\[
 |a\trans U a|\le b\trans W[B] b .
\]
It follows that \(I-\rho U\succeq(1-\rho)I\). Eliminate all
descendants before their parents. Eliminating a leaf with pivot
\(q\) and edge weight \(\rho w_{jk}\) subtracts
\(\rho^2 w_{jk}^2/q\) from the diagonal at its parent, with no
changes to the other entries. The tree of allowed continuations
depends only on the last directed edge and the unused depth.
Consequently the pivots are exactly those of \eqref{eq:rec} with
weights \(\rho w_{jk}\). In particular the final pivot at \(i\)
is \(1-\sum_j r_{ij}^{(h)}(\rho)>0\).

The recursion is increasing in the preceding values as long as the
denominators are positive. Starting with zero gives monotonicity in
\(h\). For \(h\ge1\) the denominator at \(j\) excluding \(i\)
satisfies
\[
 1-\sum_{k\sim j,\ k\ne i}r_{jk}^{(h)}(\rho)
 \ge r_{ji}^{(h)}(\rho)\ge \rho^2w_{ij}^2 .
\]
The last bound stays positive as \(\rho\) tends to one because
\(ij\) is in the positive support. Induction through the finite
depth therefore passes each quotient to the limit without dividing
by zero. The weak row bound and monotonicity pass as well.
\end{proof}

\subsection{Averaging with a vertex-dependent error}

Define
\[
 r_{ij}=\frac1n\sum_{h=1}^n r_{ij}^{(h)},\quad
 s_i=\sum_{j\sim i}r_{ij},\quad
 m_i=\max_{j\sim i}r_{ij},\quad \delta_i=1-m_i .
\]
By Lemma~\ref{lem:rows}, \(s_i\le1\). Each first iterate equals
\(w_{ij}^2\), and each of the other \(n-1\) summands is at most
one. Hence \eqref{eq:slack2} holds and \(\delta_i>0\).
Set \(d_i=1+\kappa\delta_i\) as in the proposition.

\begin{lemma}\label{lem:average}
For every oriented edge,
\begin{equation}\label{eq:supersol}
 w_{ij}^2\le r_{ji}\big(d_i-s_i+r_{ij}\big).
\end{equation}
\end{lemma}

\begin{proof}
Write
\[
 v_h=1-\sum_{k\sim i,\ k\ne j}r_{ik}^{(h)},\qquad
 v=1-s_i+r_{ij}=\frac1n\sum_{h=1}^n v_h .
\]
All these quantities are nonnegative. For \(h<n\),
\(v_h r_{ji}^{(h+1)}=w_{ij}^2\). Thus for any nonempty subset
\(E\) of \(\{0,\ldots,n-1\}\),
\begin{equation}\label{eq:cs}
 |E|^2 w_{ij}^2\le
 \Big(\sum_{h\in E}v_h\Big)
 \Big(\sum_{h\in E}r_{ji}^{(h+1)}\Big).
\end{equation}

Suppose first that \(r_{ij}=m_i\), allowing ties. Then
\(r_{ij}^{(n)}\ge m_i\) by monotonicity and
\[
 \sum_{h=0}^{n-1} v_h
   =nv+v_0-v_n
   =nv+\sum_{k\sim i,\ k\ne j} r_{ik}^{(n)}
   \le nv+\delta_i .
\]
Using all \(n\) indices in \eqref{eq:cs} proves the bound
\(w_{ij}^2\le r_{ji}(v+\delta_i/n)\).

If \(r_{ij}<m_i\) then \(s_i-r_{ij}\ge m_i\), so \(v\le\delta_i\).
Drop \(h=0\) from \eqref{eq:cs}. The first sum is now at most
\(nv\) and the second at most \(nr_{ji}\). Thus
\[
 w_{ij}^2\le\left(\frac n{n-1}\right)^2 r_{ji}v
           \le r_{ji}(v+4\delta_i/n).
\]
The last inequality uses \(2n^2-7n+4\ge0\) for integers \(n\ge3\),
which is equivalent to \((n/(n-1))^2\le 1+4/n\). This proves
\eqref{eq:supersol} in both cases.
\end{proof}

In the second case the omitted denominator \(v_0\) equals one. Its
cost would be too large if estimated by \(1/n\) independently of
\(\delta_i\). Omitting it replaces this cost by a factor close to
one multiplying \(v\), which is already small.

\subsection{Solving the recursion after changing the diagonal}

\begin{proof}[Proof of Proposition~\ref{prop:repr}]
Restart with \(b_{ij}^{(0)}=0\) and use the fixed numbers \(d_j\)
to define, now for all \(\ell\ge0\),
\[
 b_{ij}^{(\ell+1)}
   =\frac{w_{ij}^2}
     {d_j-\sum_{k\sim j,\ k\ne i}b_{jk}^{(\ell)}}.
\]
If \(0\le b_{jk}^{(\ell)}\le r_{jk}\) for all directed edges,
the denominator is at least \(d_j-s_j+r_{ji}>0\).
By \eqref{eq:supersol} with indices interchanged the next value is
at most \(r_{ij}\). Induction gives this bound for all \(\ell\).
Monotonicity from the zero start gives limits
\(0<b_{ij}\le r_{ij}\), and the denominators are bounded below
by \(d_j-s_j\ge\kappa\delta_j>0\).

Let \(y_i=d_i-\sum_j b_{ij}\). Then \(y_i\ge\kappa\delta_i\),
and passage to the limit gives
\[
 w_{ij}^2=b_{ij}(y_j+b_{ji})=b_{ji}(y_i+b_{ij}).
\]
Canceling the product yields \(b_{ij}y_j=b_{ji}y_i\). Hence the
number \(x_{ij}=b_{ij}/y_i=b_{ji}/y_j\) is symmetric. Substitution
shows \(w_{ij}^2=y_i y_j x_{ij}(1+x_{ij})\), proving the edge
identity. Summing \(b_{ij}=y_i x_{ij}\) proves the row identity.
Finally \(y_i\max_j x_{ij}=\max_j b_{ij}\le m_i\), which implies
the remaining inequality in \eqref{eq:slack}.
\end{proof}

\section[A scalar inequality]{A scalar inequality for 74 incidences}
\label{sec:scalar}

Set the constants
\[
 C=2.4542,\qquad \mu=4.2,\qquad a=0.02826 .
\]
Every terminating decimal in the proof represents an exact rational.
Define for \(x\ge0\)
\[
 L(x)=f(x)|C+\log f(x)|,\qquad
 J(x)=(1+x)(C+\log(1+x)),
\]
with \(L(0)=0\). For \(0<v\le d\) write
\(H_d(v)=v(1+\log(d/v))\), so \(H_1=H\) on \((0,1]\).

\begin{proposition}\label{prop:scalar}
For \(1\le k\le74\), let \(x_1,\ldots,x_k\ge0\) and write
\[
 X=\sum_j x_j,\quad S=1+X,\quad M=\max_j x_j,\quad
 Y=X-M,\quad \Delta=1+Y.
\]
Then
\begin{equation}\label{eq:scalar}
 J(X)-\sum_{j=1}^k L(x_j)\ \ge\ \frac1{12000}H_S(\Delta).
\end{equation}
\end{proposition}

The role of the largest coordinate can be seen when \(k=1\) and
\(x_1\) is large. The two leading terms are then both of size
\(x_1\log x_1\), and their difference is only of order
\(\log x_1\). On the other hand, when several coordinates are
comparable to \(S\), the right side in \eqref{eq:scalar} is of
order \(S\). A bound confined to either regime would miss the
behavior required of the sum after one large coordinate is removed.

\subsection{Rational bounds for logarithms}

We record the elementary estimates used in certifying the strict
inequalities. Table~\ref{tab:logs} gives one-sided bounds or a pair
of bounds. For an argument \(q=2^m r\), \(1\le r<2\), put
\[
 \begin{aligned}
 t(u)&=\frac{u-1}{u+1},&
 P_6(u)&=2\sum_{j=0}^6\frac{t(u)^{2j+1}}{2j+1},\\
 E_6(u)&=\frac{2t(u)^{15}}{15(1-t(u)^2)}.&
 \end{aligned}
\]
Integration of the finite geometric expansion of \(2/(1-t^2)\)
between zero and \(t(u)\) gives
\(0\le \log u-P_6(u)\le E_6(u)\) for \(1\le u\le2\).
In particular, with \(A=P_6(r)+mP_6(2)\),
\begin{equation}\label{eq:logcert}
 A+\min(m,0)E_6(2)\le\log q
 \le A+E_6(r)+\max(m,0)E_6(2).
\end{equation}
Both endpoints are rational. The table follows by substitution in
\eqref{eq:logcert}, with the middle columns supplying the inputs.

\begin{table}[ht]
\centering
\caption{Strict log bounds. A dash denotes an unused endpoint.}
\label{tab:logs}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(q\)&\(m\)&\(t(r)\)&lower&upper\\
\midrule
\(0.0255\)&\(-6\)&\(79/329\)&\(-3.66908\)&---\\
\(0.34\)&\(-2\)&\(9/59\)&\(-1.079\)&---\\
\(0.35\)&\(-2\)&\(1/6\)&\(-1.0499\)&\(-1.0498\)\\
\(2.1085\)&\(1\)&\(217/8217\)&\(0.7458\)&---\\
\(2.2\)&\(1\)&\(1/21\)&\(0.78\)&---\\
\(1.625\)&\(0\)&\(5/21\)&---&\(0.5\)\\
\(277/43\)&\(2\)&\(105/449\)&---&\(1.864\)\\
\(4432/49\)&\(6\)&\(81/473\)&\(4.504\)&---\\
\(10\)&\(3\)&\(1/9\)&---&\(2.4\)\\
\(8\)&\(3\)&\(0\)&\(2\)&---\\
\bottomrule
\end{tabular}
\end{table}

For example, at \(q=0.0255\) we have \(r=204/125\) and the lower
endpoint is
\[
 2\sum_{j=0}^6
 \frac{(79/329)^{2j+1}-6(1/3)^{2j+1}}{2j+1}
 -\frac{12(1/3)^{15}}{15(1-1/9)}>-3.66908.
\]
The negative coefficient of \(\log 2\) uses its upper approximation.
For the ratios in the last part of the proof the coefficient is
positive, and the lower bound for \(\log(4432/49)\) uses just
the sum \(A\).

\subsection{A linear majorant on a bounded interval}

\begin{lemma}\label{lem:linear}
For \(0\le x\le6/5\),
\begin{equation}\label{eq:linear}
 L(x)\le\mu x+a .
\end{equation}
\end{lemma}

\begin{proof}
Write \(v=f(x)\), so that \(x=x(v)\). Since \(v^2=x(1+x)\),
\begin{equation}\label{eq:inverse}
 \frac{v^2}{1+v^2}\le x(v)\le v^2 .
\end{equation}

\smallskip
\noindent\emph{Negative sign.}
If \(C+\log v<0\), then \(v<0.1\) by \(\log 10<2.4<C\).
The function \(-v(C+\log v)\) is concave. Its tangent at
\(v_0=0.0255\) has intercept \(v_0\) and slope
\(-1-C-\log v_0<0.21488\). Hence for \(0<v\le0.034\),
\[
 \begin{aligned}
 L(x)-\mu x
 &\le 0.0255+0.21488v-4.195v^2\\
 &\le 0.0255+\frac{0.21488^2}{16.78}<0.02826.
 \end{aligned}
\]
Here \(4.195(1+0.034^2)<4.2\), as required by
\eqref{eq:inverse}. For \(0.034\le v\le0.1\), the corresponding
coefficient \(4.15\) is valid since \(4.15(1+0.1^2)<4.2\).
The quadratic \(0.0255+0.21488v-4.15v^2\) decreases on this
interval and is less than \(a\) at \(0.034\).

\smallskip
\noindent\emph{Positive sign.}
Consider on the whole interval \(0\le v\le f(6/5)\) the function
\(P(v)=v(C+\log v)-\mu x(v)\), with \(P(0)=0\). On the interior
\[
 P'(v)=1+C+\log v-\frac{2\mu v}{\sqrt{1+4v^2}},
 \qquad
 P''(v)=\frac1v-\frac{2\mu}{(1+4v^2)^{3/2}}.
\]
The sign of \(P''\) is the sign of
\((1+4v^2)^{3/2}/v-2\mu\). The logarithmic derivative of
the ratio is \((8v^2-1)/(v(1+4v^2))\), so the ratio decreases up
to \(v=1/\sqrt8\) and then increases. Thus \(P''<0\) on a single
interval. It contains
\([0.34,0.35]\), since \(1.49^{3/2}<2\mu\cdot0.34\).
On either side of this interval \(P'\) increases, and inside it
\(P'\) decreases. Thus \(P'\) can change sign from positive to
negative at most once. Such a change must lie strictly inside the
interval of concavity.

For clarity, the following endpoint tests locate that change of sign.
Using \(\sqrt{1.4624}>1.209\) and
\(1.22065<\sqrt{1.49}<1.22066\), all by squaring, gives
\[
 \begin{aligned}
 P'(0.34)&>3.4542-1.079-2.856/1.209>0,\\
 P'(0.35)&>3.4542-1.0499-2.94/1.22065>-0.005,\\
 P'(0.35)&<3.4542-1.0498-2.94/1.22066<0,\\
 P(0.35)&<0.35(2.4542-1.0498)-2.1(1.22065-1)
          <0.02818 .
 \end{aligned}
\]
The unique possible interior maximum lies between \(0.34\) and
\(0.35\). The tangent at \(0.35\) there gives the upper bound
\(0.02818+0.005\cdot0.01<a\).
At the right endpoint, \(f(6/5)=\sqrt{2.64}<1.625\) gives
\[
 P(f(6/5))<1.625(C+0.5)-6\mu/5<0.
\]
The left endpoint has value zero. This completes the proof for both
signs, including \(v=0\) by continuity.
\end{proof}

\subsection{The bounded case of Proposition~\ref{prop:scalar}}

Assume \(M\le6/5\). The tangent to \(S(C+\log S)\) of slope \(\mu\)
is attained at \(S_0=\exp(\mu-C-1)=\exp(0.7458)<2.1085\). Using
\eqref{eq:linear} on every coordinate gives
\begin{align}
 J(X)-\sum_j L(x_j)
 &\ge \mu-S_0-74a+D(S,S_0),\label{eq:bounded}\\
 D(S,S_0)&=S\log(S/S_0)-S+S_0\ge0.\notag
\end{align}
The constant part exceeds
\(4.2-2.1085-74\cdot0.02826=0.00026\).
For \(S\le3\) this is greater than \(S/12000\). When \(S\ge3\),
the second derivative \(1/u\) of \(u(C+\log u)\) is at least
\(1/S\) between \(S_0\) and \(S\). Thus
\[
 D(S,S_0)\ge\frac{(S-S_0)^2}{2S}>\frac{S}{32},
\]
since \(S_0<3S/4\). Finally \(H_S(v)\) is increasing on
\((0,S]\) by its derivative \(\log(S/v)\), so
\(H_S(\Delta)\le S\). This proves \eqref{eq:scalar} in the bounded
case. The constant in \eqref{eq:bounded} is where the precise count
of incidences first matters.

\subsection{One or more large coordinates}

\begin{lemma}\label{lem:large}
For \(x\ge6/5\) one has \(L'(x)<J'(x)\) and \(L(x)<xJ'(x)\).
\end{lemma}

\begin{proof}
In this range the logarithm in the absolute value has positive
sum with \(C\), and
\[
 L'(x)=f'(x)(1+C+\log f(x)),\qquad f'(x)=\frac{1+2x}{2f(x)} .
\]
We have
\[
 \begin{aligned}
 \log\frac{1+x}{f(x)}
     &=\tfrac12\log(1+1/x)>\frac1{1+2x},\\
 1-\frac1{f'(x)}
     &=\frac1{(1+2x)(1+2x+2f(x))}.
 \end{aligned}
\]
The first inequality follows from integrating \(1/(1-t^2)>1\)
on \(0<t<1/(1+2x)\). For the second use
\((1+2x)^2-4f(x)^2=1\).
Since \(C<3x\), \(\log(1+x)<x\) and \(f(x)>x\),
\[
 J'(x)=1+C+\log(1+x)<1+4x<1+2x+2f(x).
\]
Consequently
\[
 \frac{J'(x)-L'(x)}{f'(x)}
  =\log\frac{1+x}{f(x)}-J'(x)\left(1-\frac1{f'(x)}\right)>0 .
\]
Now \(L(x)-xJ'(x)\) has negative derivative since \(J''(x)>0\).
At \(x=6/5\) the endpoint test in Lemma~\ref{lem:linear} gives
\(L(x)<\mu x\), and \(J'(6/5)>\mu\) by \(\log(2.2)>0.78\).
\end{proof}

Assume \(M\ge6/5\), and distinguish one coordinate equal to \(M\).
Each other coordinate \(x\) satisfies both
\begin{equation}\label{eq:twoenvelopes}
 L(x)\le a+xJ'(M),\qquad
 L(x)\le a+\mu x+x\log(1+x).
\end{equation}
For \(x\le6/5\) use Lemma~\ref{lem:linear} and \(J'(M)>\mu\).
For larger \(x\) use Lemma~\ref{lem:large}, the monotonicity of
\(J'\), and \(1+C<\mu\).

Let \(G=J(X)-\sum_jL(x_j)\), \(B_0=J(M)-L(M)-73a\) and
\(R=(1+M)/(1+Y)\). Summing the first estimate in
\eqref{eq:twoenvelopes} and retaining the tangent remainder gives
\begin{equation}\label{eq:int}
 G-B_0\ge \int_0^Y\log\left(1+\frac{t}{1+M}\right)\,dt\ge0.
\end{equation}
Summing the second, using \(x\le Y\) for every other coordinate
and \(J(M+Y)-J(M)\ge YJ'(M)\), gives
\begin{equation}\label{eq:ratio}
 G-B_0\ge Y(\log R-0.7458).
\end{equation}

We first bound \(B_0\). Put \(V=f(M)\) and
\(U=1+\log(S/\Delta)\). Expanding \(J(M)-L(M)\) yields
\[
 B_0=(1+M-V)(C+\log(1+M))
      +\frac V2\log(1+1/M)-73a.
\]
Here \(1+M-V>1/2\) by squaring. The logarithm inequality in
Lemma~\ref{lem:large} gives
\[
 \frac V2\log(1+1/M)>
 \frac{V}{1+2M}=\frac12\sqrt{1-\frac1{(1+2M)^2}}>0.47 .
\]
Consequently, writing \(t=\log(1+M)>0.78\),
\[
 B_0>\tfrac12(C+t)+0.47-73a
       \ge 0.01(1+t)\ge 0.01U.
\]
The middle inequality follows already at \(t=0.78\) and improves
with \(t\), and the last uses \(S/\Delta=1+M/(1+Y)\le1+M\).

It remains to pay for the factor \(1+Y\). If \(Y<1\),
\eqref{eq:int} and \(B_0\) suffice. For \(Y\ge1\), distinguish
two ranges.
\begin{itemize}
\item If \(R\ge8\), then \(\log R>2\) and
\(U\le1+\log(1+R)\le1+\log R+1/8\).
Thus \(\log R-0.7458\ge U/3\) and
\eqref{eq:ratio} gives \(G-B_0\ge YU/3\).
\item If \(R<8\), then \(U\le1+\log 9<4\). On \(Y/2\le t\le Y\)
we have \(t/(1+M)\ge 1/32\), since \(1+M<8(1+Y)\le16Y\).
Using \(\log(1+s)\ge s/(1+s)\) in \eqref{eq:int} gives
\(G-B_0\ge Y/66\ge YU/264\).
\end{itemize}
In each case \(G\ge (1+Y)U/12000\), as claimed. This completes
the proof of Proposition~\ref{prop:scalar}.

\section[The derivative]{The derivative at a singular input}
\label{sec:deriv}

We now fix
\[
 n=10^6,\qquad \kappa=4/n,\qquad \gamma=10^{-5}.
\]
For a nonnegative symmetric matrix \(W\) of zero diagonal define the
symmetric matrix \(K(W)\) by
\[
 K(W)_{ij}=\begin{cases}
   w_{ij}\log w_{ij},&w_{ij}>0,\\
   0,&w_{ij}=0.
 \end{cases}
\]
This is the derivative of \(W^{\circ p}\) at \(p=1\).
The sign of its quadratic form on the least eigenspace is central.

\begin{proposition}\label{prop:kernel}
Suppose \(I+W\succeq0\), \(\Delta(G_W)\le74\) and
\(\og(G_W)>2n+1\). For each \(z\in\ker(I+W)\) we have
\[
 z\trans K(W)z\ge0.
\]
If every edge weight is strictly less than one, then
\begin{equation}\label{eq:kernel}
 z\trans K(W)z\ge \gamma\sum_{i:\,\deg(i)>0}H(\delta_i)z_i^2
 \ \ge\ \frac{\gamma}{n} H(1-m^2)\|z\|_2^2 ,
\end{equation}
where the \(\delta_i\) are from Proposition~\ref{prop:repr} on
the nonisolated vertices, and \(m=\max_{ij}w_{ij}\).
\end{proposition}

\begin{proof}
On any isolated vertex the kernel vector is zero. A unit edge lies
in an isolated pair, on which \(K(W)\) vanishes, by
Section~\ref{sec:background}. We may remove these components and
assume the hypotheses of Proposition~\ref{prop:repr}. If nothing
remains, the assertions follow directly.

Apply that proposition and set \(\theta_i=C-\log y_i\).
On each edge \eqref{eq:repr} gives
\begin{equation}\label{eq:identitylog}
 \log w_{ij}=C+\log f(x_{ij})-\frac{\theta_i+\theta_j}{2}.
\end{equation}
By symmetry and \(Wz=-z\), the last term of \eqref{eq:identitylog}
contributes
\[
 -\sum_i\theta_i z_i(Wz)_i=\sum_i\theta_i z_i^2
\]
to \(z\trans K(W)z\). For the other terms gather the two orientations
of an edge and use
\[
 2\sqrt{y_i y_j}|z_i z_j|\le y_i z_i^2+y_j z_j^2.
\]
The definition of \(L\) then gives
\begin{equation}\label{eq:row}
 z\trans K(W)z\ge
 \sum_i z_i^2\left(\theta_i-y_i\sum_{j\sim i}L(x_{ij})\right).
\end{equation}
The argument imposes no sign condition on \(z_i z_j\). It uses the
same \(x_{ij}\) at both ends of the edge.

Fix a row and drop its index. Use \(X,S,M,\Delta\) as in
Proposition~\ref{prop:scalar} with entries \(x_{ij}\) of this row.
Equations \eqref{eq:repr} and \eqref{eq:slack} say
\[
 yS=d,\qquad y\Delta=d-yM\ge\delta,\qquad
 \theta=C+\log S-\log d .
\]
It follows that the coefficient in parentheses in \eqref{eq:row}
equals
\[
 y\left(J(X)-\sum_j L(x_{ij})\right)
      -(d-1)(C+\log S)-\log d.
\]
In particular the exact coefficient involves a subtraction even
after applying the scalar bound. Its first term is at least
\[
 \frac{y}{12000}H_S(\Delta)
 =\frac1{12000}H_d(y\Delta)
 \ge\frac1{12000}H(\delta).
\]
Indeed \(H_d\) increases up to \(d\), and \(d\ge1\).

For the subtracted terms we have \(1\le d=1+\kappa\delta\le2\)
and \(y\ge\kappa\delta\). Thus
\begin{align*}
 (d-1)(C+\log S)+\log d
 &\le \kappa\delta\big(C+1+\log(2/\kappa)+\log(1/\delta)\big)\\
 &\le \kappa\big(C+1+\log(2/\kappa)\big)H(\delta).
\end{align*}
Since \(2/\kappa=500\,000<10^6\) and \(\log 10<2.4\),
\[
 \frac1{12000}-\kappa\big(C+1+\log(2/\kappa)\big)
 >\frac1{12000}-4\cdot10^{-6}\cdot17.8542>10^{-5}.
\]
The first inequality in \eqref{eq:kernel} follows. For the second,
\eqref{eq:slack2} gives \(\delta_i\ge(1-m^2)/n\), and
\(H(v/n)\ge H(v)/n\) for \(0\le v\le1\). The isolated coordinates
of \(z\) vanish, so the estimate has the indicated full norm.
\end{proof}

\subsection{A direct continuation argument}

For the qualitative conclusion one may work directly with singular
powered inputs. We give the argument to make explicit the role of
possible multiple zero eigenvalues. After the reductions in
Section~\ref{sec:background}, take \(0\le w_{ij}<1\) and put
\(A(t)=I+W^{\circ t}\) for \(t>0\). This path is real analytic
since every zero entry is constant.

Suppose \(A(t)\succeq0\) and \(E=\ker A(t)\ne0\). On this kernel,
\[
 z\trans A'(t)z=\frac1t z\trans K(W^{\circ t})z>0
 \qquad(0\ne z\in E)
\]
by Proposition~\ref{prop:kernel}. In the decomposition
\(E\oplus E^\perp\), the lower diagonal block of \(A(t+h)\)
remains positive definite for \(h\) sufficiently small and has
bounded inverse. The off-diagonal block is \(O(h)\) in operator
norm. The Schur complement on \(E\) therefore has the form
\[
 h\,A'(t)|_E+O(h^2)
\]
where the restriction is a compression as a quadratic form.
The least eigenvalue of the compression is strictly positive, so
the Schur complement is positive definite for all sufficiently
small \(h>0\). The same right neighborhood conclusion at positive
definite inputs follows by continuity.

If any \(A(t)\) failed to be positive semidefinite for \(t\ge1\),
the infimum of the failing powers would give a positive semidefinite
point by continuity from the left and \(A(1)\succeq0\). The right
neighborhood conclusion contradicts this infimum. This proves the
first finite-girth assertion of Theorem~\ref{thm:main}, including
the discarded components and diagonal factors by \eqref{eq:cong}.

\section[Spectral estimates]{A normalized least eigenvalue and its rate}
\label{sec:quant}

The derivative estimate also applies after normalizing an arbitrary
weighted adjacency by the magnitude of its least eigenvalue. This
gives a monotonic quantity along the whole path of positive powers,
even before the powered matrix with diagonal one becomes positive
semidefinite.

\begin{theorem}\label{thm:monotone}
Let \(W\ne0\) be a symmetric nonnegative matrix of zero diagonal,
with \(G_W\) of maximum degree at most \(74\) and odd girth greater
than \(2n+1\), where \(n=10^6\). For \(t>0\) put
\[
 s(t)=-\lambda_{\min}(W^{\circ t}),\qquad v(t)=s(t)^{1/t},
 \qquad m=\max_{i,j}w_{ij}.
\]
Then \(v\) is nonincreasing and \(v(t)\ge m\). More precisely,
for \(0<a<b\),
\begin{equation}\label{eq:integrate}
 \log\frac{v(a)}{v(b)}
 \ \ge\ \frac{\gamma}{n}\int_a^b
 H\left(1-\left(\frac{m}{v(t)}\right)^{2t}\right)
 \frac{dt}{t^2}.
\end{equation}
In particular \(v\) decreases strictly on every interval on which
it is larger than \(m\). If it reaches \(m\), it stays there.
\end{theorem}

\begin{proof}
An edge of maximum weight gives a two-by-two principal submatrix
of \(W^{\circ t}\) with negative eigenvalue \(-m^t\), proving
\(s(t)\ge m^t>0\). Let \(U=W^{\circ t}/s(t)\). Then \(I+U\)
is positive semidefinite and singular with largest off-diagonal
entry \((m/v(t))^t\le1\). Its support is \(G_W\).

The variational formula
\[
 s(t)=\max_{\|z\|_2=1} -z\trans W^{\circ t}z
\]
shows that \(s\) is locally Lipschitz, since on a compact interval
the matrix derivative has bounded norm. Thus \(\log v\) is
absolutely continuous on that interval, and \(s\) is differentiable
almost everywhere. At any point of differentiability take a unit
vector \(z\) attaining the maximum. With \(z\) held fixed, the
function \(-z\trans W^{\circ u}z\) agrees with \(s(u)\) at \(u=t\)
and is bounded above by it nearby. Their derivatives agree there.
This conclusion holds for every maximizing vector, including at
points of eigenvalue multiplicity.

Since \(Uz=-z\), the derivative identity
\[
 \frac{d}{dt}W^{\circ t}
 =\frac{s(t)}t\big((\log s(t))U+K(U)\big)
\]
gives
\[
 s'(t)=\frac{s(t)}{t}\big(\log s(t)-z\trans K(U)z\big),\qquad
 (\log v)'(t)=-\frac{z\trans K(U)z}{t^2}.
\]
For \(v(t)>m\), apply \eqref{eq:kernel}. At \(v(t)=m\)
the integrand of \eqref{eq:integrate} is zero and the weak
inequality of Proposition~\ref{prop:kernel} suffices.
Integration proves \eqref{eq:integrate}. Strict decrease on the
indicated intervals follows from positivity and continuity of the
integrand there.
\end{proof}

For comparison with the endpoint \(m\), the row sum bound
\(s(t)\le \Delta(G_W)m^t\) shows \(v(t)\to m\) as \(t\to\infty\).
If no maximum weight edge is an isolated pair, \(v(t)>m\) at each
finite \(t\), since equality would produce a unit edge in the
normalized matrix \(U\) of the proof. These conclusions have no
dependence on the number of vertices.

\subsection{Proof of the uniform lower bound}

Assume the hypotheses of Theorem~\ref{thm:quant}. The case \(m=0\)
is immediate and the case \(m=1\) follows from preservation. For
\(0<m<1\), \(v(1)\le1\). Theorem~\ref{thm:monotone} gives for
all \(p\ge1\) the stronger lower bound
\begin{equation}\label{eq:exp}
 \lambda_{\min}(I+W^{\circ p})
 \ge\min\{1-m^{p/2},\
     1-\exp(-10^{-11}(p-1)H(1-m))\}.
\end{equation}
To see this, if \(v(p)\le\sqrt m\) then \(s(p)\le m^{p/2}\).
Otherwise, for \(1\le t\le p\),
\[
 (m/v(t))^{2t}<m^t\le m,
\]
and the integral in \eqref{eq:integrate} from \(1\) to \(p\) is
bounded below, before multiplication by \(\gamma/n\), by
\(H(1-m)(1-1/p)\). Using \(\log v(1)\le0\), multiplying by \(p\)
and exponentiating gives the second alternative of \eqref{eq:exp}.
For \(p=1\) it holds directly. The least eigenvalue in question
is \(1-s(p)\), which proves the claim.

For \(u\ge0\) one has \(1-e^{-u}\ge\frac12\min\{u,1\}\) by
concavity on \([0,1]\) and monotonicity afterwards. Together with
\(-\log m\ge1-m\), this bounds the first term of
\eqref{eq:exp} below by \(\frac14\min\{p(1-m),1\}\), and the second
below by
\(\frac12\,10^{-11}\min\{(p-1)H(1-m),1\}\).
This gives \eqref{eq:twosided}.

\subsection{Sharp order on a path}

For \(1/\sqrt2\le m<1\) put \(r=1-m^2\) and take
\[
 W=\begin{pmatrix}
   0&m&0\\
   m&0&\sqrt r\\
   0&\sqrt r&0
 \end{pmatrix}.
\]
Then \(\sqrt r\le m\) and the nonzero eigenvalues of
\(W^{\circ p}\) are \(\pm\sqrt{m^{2p}+r^p}\). In particular
\(I+W\succeq0\) with zero least eigenvalue. For \(p\ge1\),
\[
 \ell(p)=\lambda_{\min}(I+W^{\circ p})
       =1-\sqrt{m^{2p}+r^p}\le1-m^p\le p(1-m).
\]
The last estimate is the tangent inequality for \(u^p\) at \(u=1\).
Clearly \(\ell(p)\le1\).

The function \(\ell\) is concave in \(p\). Indeed, each coordinate
of \((m^p,r^{p/2})\) is a nonnegative convex function. The Euclidean
norm is increasing in the nonnegative coordinates and is convex, so
its composition with this vector function is convex. The tangent
at \(p=1\) gives
\[
 \ell(p)\le(p-1)\ell'(1),\qquad
 \ell'(1)=\tfrac12\left(r\log(1/r)
             +(1-r)\log\frac1{1-r}\right).
\]
Using \((1-r)\log(1/(1-r))\le r\) gives
\(\ell'(1)\le H(r)/2\). Finally \(r\le2(1-m)\le1\), and
\[
 \tfrac12 H(r)\le \tfrac12 H(2(1-m))\le H(1-m).
\]
This proves the matching upper bound of Theorem~\ref{thm:quant}.

The example also shows why a bound proportional to \(p-1\) alone
cannot hold uniformly on all such inputs with \(m<1\). Its derivative
at one tends to zero with \(1-m\). More precisely, setting
\(\varepsilon=1-m\) gives \(r=2\varepsilon-\varepsilon^2\) and
\(\ell'(1)\sim\varepsilon\log(1/\varepsilon)\) as
\(\varepsilon\downarrow0\). The logarithmic remainder in the scalar
estimate survives the normalization and integration with exactly
this order.

\section[Weighted lifts]{Negative eigenvalues in weighted lifts}
\label{sec:lifts}

For the converse we want a fixed signed vector witnessing failure
under powering and arbitrarily large girth. A multigraph can encode
the signed vector using only a few types of vertices. We will use a
lift to separate the incident edges, while controlling every new
eigenvalue before taking powers.

Graph coverings with random permutations are studied in
\cite{AL,LP,LSV,Puder}. The distinction between the inherited and new
parts of the spectrum is central in the work of Friedman
\cite{Friedman} and Bordenave \cite{Bordenave}. For constructions by
signings and interlacing see \cite{MSS,HPS}. Fang
\cite{FangGirth,FangOdd} uses weighted coverings with prescribed
cycle signs. Here the needed estimate is two-sided, with a fixed
strict gap from the norm of a weighted tree. We invoke the random
permutation theorem of Bordenave and Collins \cite{BC} in its
matrix coefficient form. We give details of the specialization
because parallel edges with unequal roles in the old and new
spectra can otherwise cause ambiguity.

\subsection{The deterministic data}

Let \(B\) be a finite connected loopless undirected multigraph.
Distinct parallel edges are individually labeled, and an edge \(e\)
carries a weight \(w_e>0\). Denote by \(A_B(t)\) the matrix with
zero diagonal and entries
\[
 A_B(t)_{ij}=\sum_{e:\,i\leftrightarrow j} w_e^t\qquad(i\ne j).
\]
In general \(A_B(t)\ne A_B(1)^{\circ t}\). The expression on the
left powers edges separately. Write \(\mathcal T_B\) for the
universal covering tree with inherited weights and
\(\rho_B=\|A_{\mathcal T_B}\|\) for the adjacency operator norm
on \(\ell^2\) of its vertices. This is a bounded self-adjoint
operator since the weighted degrees are bounded. One model for
\(\mathcal T_B\) is the tree of all finite walks without immediate
reversals starting at one base vertex. In this model a reversal
means traversal of the same labeled edge backwards.

\begin{proposition}\label{prop:transfer}
Suppose \(T>0\) satisfies
\begin{equation}\label{eq:liftcond}
 \lambda_{\min}(A_B(1))\ge-T,\qquad \rho_B<T.
\end{equation}
For every \(h\ge3\) there is a finite simple lift \(G\) of \(B\)
of girth at least \(h\) whose weighted adjacency \(A_G(1)\)
satisfies
\[
 I+W\succeq0,\qquad W=T^{-1}A_G(1).
\]
For all \(p>0\) the spectrum of \(I+W^{\circ p}\) contains that of
\(I+T^{-p}A_B(p)\), with multiplicities at least those of the
latter. If every weighted degree of \(B\) equals a constant \(d>T\),
the lift can be taken connected.
\end{proposition}

The weak inequality for the old spectrum in \eqref{eq:liftcond}
allows a singular input. The strict inequality for the covering
tree leaves room for the error in approximating its spectrum by a
finite lift.

\subsection{The lift and the new subspace}

Choose a reference orientation \(i_e\to j_e\) of each edge \(e\).
For each positive integer \(N\), let \(\sigma_e\) be independent
uniform permutations of \([N]=\{1,\ldots,N\}\). Join
\((i_e,a)\) to \((j_e,\sigma_e(a))\) for each \(a\in[N]\).
Use the inverse permutation for the reverse orientation and keep
the weight \(w_e\). The resulting multigraph \(G_N\) has no loops.
A pair of its parallel edges will be counted as a cycle of
length two.

Let \(P_e\) be the permutation matrix sending the basis vector at
\(a\) to that at \(\sigma_e(a)\), let \(q=|V(B)|\), and use
\(E_{ij}\) for matrix units on \(\C^q\). Then
\begin{equation}\label{eq:operator}
 A_{G_N}(1)=\sum_{e\in E(B)}
  \left(C_e\otimes P_e+C_e^*\otimes P_e^*\right),\qquad
 C_e=w_e E_{j_e i_e}.
\end{equation}
The subspace of vectors constant on each fiber,
\(\C^q\otimes\operatorname{span}\{\1_N\}\), is invariant, and the
restriction is unitarily equivalent to \(A_B(1)\) using the unit
constant vector \(\1_N/\sqrt N\). Its orthogonal complement
\(\mathcal H_0=\C^q\otimes\1_N^\perp\) is invariant by symmetry.

\begin{lemma}\label{lem:free}
For every \(\eta>0\),
\[
 \mathbb P\big(\|A_{G_N}(1)|_{\mathcal H_0}\|>\rho_B+\eta\big)
     \longrightarrow0 \quad(N\to\infty).
\]
\end{lemma}

\begin{proof}
Use \cite[Theorem 2]{BC} with fixed coefficient size \(q\), zero
constant coefficient, and an inverse pair of indices for each
labeled edge. The random matrices of the first members of the pairs
are independent uniform permutation matrices and the second
members are their adjoints. The corresponding coefficients in
\eqref{eq:operator} are adjoints, so the operator is self-adjoint.
There are no indices representing a self-inverse generator. These
are exactly the pairing and independence hypotheses of that theorem.
Its spectral convergence on \(\mathcal H_0\) gives the asserted upper
bound in probability with the norm of the following operator in
place of \(\rho_B\):
\[
 \mathcal A=\sum_{e\in E(B)}
   (C_e\otimes L_{g_e}+C_e^*\otimes L_{g_e}^{*}),
\]
where \(g_e\) are the free generators of the free group
\(\mathbb F\) on \(E(B)\), and \(L_g\) acts by left translation
on \(\ell^2(\mathbb F)\).

View \(\mathcal A\) as a weighted adjacency on \(V(B)\times
\mathbb F\). Over each oriented edge there is exactly one permitted
step from each vertex above its tail, multiplying the group
coordinate by \(g_e\) or \(g_e^{-1}\) on the left. Hence each
component covers \(B\). A walk with no immediate reversals traces
a reduced word, since distinct edge labels give distinct free
generators, even on parallel edges. A nonempty such walk cannot
return to the starting group coordinate. Thus each component is
a tree covering \(B\), and is a weighted copy of \(\mathcal T_B\).
The norm of their orthogonal direct sum is \(\rho_B\), proving
the claim.
\end{proof}

\subsection{Excluding short cycles}

We give the counting argument to allow for words that are powers
and for cycles of length two. For related questions on words in
random permutations see \cite{Nica,Benaych,LP,PZ}. Here only the
probability of excluding a fixed finite list of lengths is needed.

\begin{lemma}\label{lem:cycles}
Fix an integer \(h\ge3\). For the above random lifts let \(X_N\)
be the number of unoriented simple cycles of lengths
\(2,\ldots,h-1\), counting a pair of distinct parallel edges once.
Then
\[
 \lim_{N\to\infty}\mathbb P(X_N=0)=e^{-\lambda_h}>0,\qquad
 \lambda_h=\sum_{\ell=2}^{h-1}\frac{b_\ell}{2\ell},
\]
where \(b_\ell\) counts the rooted directed closed walks of length
\(\ell\) in \(B\) with labeled edges and no immediate reversal,
including across the root.
\end{lemma}

\begin{proof}
A rooted directed closed walk of length \(\ell\) specifies the
sequence of its \(\ell\) vertices, beginning at the root, and
\(\ell\) oriented edges including the return edge. It can project
from a simple cycle in \(G_N\) only if cyclically consecutive edges
are never inverse to each other. This follows from the unique lift
of a step with a specified label from a specified vertex. For
\(\ell=2\) the two traversals must use different labels.

Conversely, fix such a projected walk. Let \(c_i\) be the number of
its positions over \(i\), and \(m_e\) the number of its steps using
label \(e\) in either direction. To obtain distinct lifted vertices
we can assign sheets in
\[
 \prod_i (N)_{c_i}
\]
ways, where \((N)_a=N(N-1)\cdots(N-a+1)\) and \((N)_0=1\).
Each assigned step prescribes a value of \(\sigma_e\) in its
reference orientation. For each \(e\) the inputs to these
prescriptions are distinct, as are their outputs. Indeed, a repeated
input would require using the same lifted vertex twice over
\(i_e\), or using the same label twice at a single position. The
first possibility is excluded by distinctness, and the second
would be an immediate reversal. The argument for outputs is the
same. Thus the probability of meeting all the prescriptions is
\[
 \prod_e (N)_{m_e}^{-1}.
\]
Both \(\sum_i c_i\) and \(\sum_e m_e\) equal \(\ell\), so the
product of the count and the probability tends to one.

Every actual unoriented simple cycle in the lift has \(2\ell\)
representations by a root and a direction. For length two one
chooses one of the two vertices and one of the two edges as the
first step. This division takes place on lifted cycles. Even if
the projected sequence has a shorter period, the lifted vertices
distinguish the roots. Summing and dividing gives
\(\mathbb E X_N\to\lambda_h\).

For a fixed \(k\) consider the falling factorial moment
\(\mathbb E (X_N)_k\), so the \(k\) cycles in a tuple are ordered
and pairwise distinct. First require their vertex sets to be
disjoint. For a given tuple of rooted directed projections the same
count holds with \(c_i,m_e\) totaled over the tuple, including
distinctness over a base vertex across different cycles. The ratio
of products of falling factorials again tends to one. On dividing
by the product of the \(2\ell\) factors and summing over the finitely
many choices, this contribution tends to \(\lambda_h^k\).

For overlapping tuples group the finitely many possibilities
according to the union of their vertices and labeled lifted edges,
with all identifications recorded. If two prescriptions for the same
label conflict, their contribution is zero. If a prescription
occurs twice it describes the same lifted edge and is counted once
in the union. For a consistent union with \(V\) distinct vertices
and \(E\) distinct edges, there are \(O(N^V)\) assignments and
the probability of each is \(O(N^{-E})\), by the same permutation
count. Every component of the union contains a cycle. At least one
component contains two distinct cycles. A connected multigraph with
exactly as many edges as vertices has just one cycle, as is seen by
removing a spanning tree and adding back its single remaining edge.
Hence \(E\ge V+1\), and all overlapping tuples contribute
\(O(N^{-1})\). This proves the asserted factorial moment limits.

For completeness, inclusion--exclusion truncated at successive
odd and even orders bounds \(\mathbb P(X_N=0)\) between
\[
 \sum_{k=0}^{2r+1}\frac{(-1)^k}{k!}\mathbb E(X_N)_k
 \quad\text{and}\quad
 \sum_{k=0}^{2r}\frac{(-1)^k}{k!}\mathbb E(X_N)_k .
\]
Taking \(N\to\infty\) at fixed \(r\) and then \(r\to\infty\)
gives \(e^{-\lambda_h}\), as required.
\end{proof}

\subsection{Putting the two events together}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Take \(0<\eta<T-\rho_B\). The event in Lemma~\ref{lem:cycles} has
probability bounded below by a positive constant for all sufficiently
large \(N\), whereas the exceptional event in Lemma~\ref{lem:free}
has probability tending to zero. Their difference has positive
probability. Thus there exists a lift \(G\) with no cycles of length
less than \(h\) and with new spectral norm less than \(T\).
The condition on length two and the absence of base loops make
\(G\) simple. No independence of the spectral and cycle events is
required, and \(N\) may depend on \(h\).

The old eigenvalues are those of \(A_B(1)\), and all new
eigenvalues lie in \((-T,T)\). Thus \(I+T^{-1}A_G(1)\succeq0\)
by \eqref{eq:liftcond}. Since the lift is simple, every positive
off-diagonal entry of \(W\) has the form \(w_e/T\) for one edge.
Consequently on fiber constants \(I+W^{\circ p}\) acts as
\(I+T^{-p}A_B(p)\) for every \(p>0\).

If all weighted degrees are \(d>T\), the base eigenvalue \(d\)
is simple. For instance the quadratic form of \(dI-A_B(1)\) is a
sum of weighted squares of differences along edges, with kernel
the constants by connectedness. No new eigenvalue equals \(d\).
The same quadratic form argument on the lift shows that the
multiplicity of \(d\) counts its connected components. Hence this
lift is connected.
\end{proof}

\section[The covering tree]{The norm on the covering tree}
\label{sec:treebound}

The preceding criterion reduces the example to two small
inequalities. The first involves the old spectrum and can be read
off a quotient. For the second one may bound the tree norm by
assigning diagonal terms to the ends of each edge. We prove the
formula for a common list of incident weights to clarify the accuracy
of this bound. It also gives the reason for the function \(f\) in the
upper bound.

\subsection{An upper bound from squares}

For \(s>0\) and an edge of weight \(w\), put
\[
 X_s(w)=x(w/s)=\frac{\sqrt{1+4(w/s)^2}-1}{2}.
\]
Orient the covering tree away from a root \(o\). For a parent
\(a\) and child \(b\) and a real vector \(z\) on the tree, the
identity
\begin{align}
 &s X_s(w) z_a^2+s(1+X_s(w))z_b^2-2w z_a z_b\notag\\
 &\hspace{15mm}=s\big(\sqrt{X_s(w)}z_a
                -\sqrt{1+X_s(w)}z_b\big)^2\label{eq:edgetree}
\end{align}
holds since \(f(X_s(w))=w/s\). Sum over edges on a vector of
finite support. Every nonroot vertex receives the extra \(s\) term
exactly once, while the root receives none. Replacing \(z\) with
\(|z|\) controls the absolute value of the quadratic form, giving
\begin{equation}\label{eq:normup}
 \rho_B\le\max_{i\in V(B)}
     s\left(1+\sum_{e\ni i}X_s(w_e)\right).
\end{equation}
The sums count parallel edges separately. The norm bound follows
by density and self-adjointness. Taking \(s=1\) will suffice for
our example.

\begin{proposition}\label{prop:exactnorm}
Assume every vertex of \(B\) has the same list of incident positive
weights \(w_1,\ldots,w_D\), counted with multiplicity, where \(D\ge3\).
Then
\[
 \rho_B=\min_{s>0}\Phi(s),\qquad
 \Phi(s)= s+\frac12\sum_{i=1}^D\big(\sqrt{s^2+4w_i^2}-s\big).
\]
The unique minimizer is the positive solution of
\[
 \sum_{i=1}^D \frac{X_s(w_i)}{1+2X_s(w_i)}=1 .
\]
\end{proposition}

\begin{proof}
The expression \(\Phi(s)\) equals the right side of
\eqref{eq:normup}. It has strictly positive second derivative, and
\[
 \Phi'(s)=1-\frac12\sum_{i=1}^D
          \left(1-\frac{s}{\sqrt{s^2+4w_i^2}}\right).
\]
Its limiting values for the derivative at zero and infinity are
\(1-D/2<0\) and \(1\), respectively. Thus there is a unique
minimizer with the indicated equation.

Fix that \(s\) and write
\[
 X_i=X_s(w_i),\qquad q_i=\frac{X_i}{1+X_i},\qquad
 \pi_i=\frac{q_i}{1+q_i}=\frac{X_i}{1+2X_i}.
\]
We have \(0<q_i<1\) and \(\sum_i\pi_i=1\).
Give the edges of the tree types \(1,\ldots,D\), consistently
at both endpoints, with one edge of type \(i\) and weight \(w_i\)
at each vertex. This can be done outwards from the root since
the edge to the parent specifies only one of the occurrences of
its weight. No such labeling of the finite base is needed.

Set \(z_o=1\) and prescribe \(z_b=\sqrt{q_i}\,z_a\) on each
parent-child edge of type \(i\). This makes the square in
\eqref{eq:edgetree} zero. Write \(P_k(i)\) for the sum of \(z_b^2\)
over vertices at depth \(k\) whose incoming edge has type \(i\).
Then
\[
 P_1(i)=q_i,\qquad P_{k+1}(i)=q_i\sum_{j\ne i}P_k(j).
\]
The recurrence has nonnegative coefficients and fixes the vector
\(\pi\), since \(q_i(1-\pi_i)=\pi_i\). As
\(\pi_i\le q_i\le2\pi_i\), induction gives
\[
 \pi_i\le P_k(i)\le2\pi_i,\qquad
 1\le\sum_i P_k(i)\le2\quad(k\ge1).
\]
In particular truncation \(z^{[R]}\) to depths at most \(R\)
gives squared norm at least \(1+R\).

Now sum \eqref{eq:edgetree} on this truncation. The only nonzero
squares arise at edges from depth \(R\) to \(R+1\). Their sum is at
most \(2s\sum_i X_i\) for \(R\ge1\), by the level bound. There is
also a missing root term \(s z_o^2=s\) when using \(\Phi(s)\) as
the common diagonal. Thus
\[
 0\le \Phi(s)\|z^{[R]}\|_2^2
      -\langle z^{[R]},A_{\mathcal T_B}z^{[R]}\rangle
 \le s+2s\sum_i X_i .
\]
Divide by the squared norm and let \(R\to\infty\). This proves
\(\rho_B\ge\Phi(s)\) and establishes the formula.
\end{proof}

For equal weights \(w\) the equation becomes
\((D-2)X_s(w)=1\), and substitution gives
\(\rho_B=2w\sqrt{D-1}\). With two unequal classes of weights the
single parameter in \(\Phi\) allows one to estimate both classes
at once. Using the maximum weight on every edge would lose the
needed gap.

\subsection{Why the tree enters the transfer criterion}

There is also a converse to the weak part of
\eqref{eq:liftcond}. Suppose a fixed weighted base \(B\) admits
finite simple lifts of arbitrarily large girth on which
\(I+T^{-1}A_G(1)\succeq0\). The old spectrum necessarily satisfies
\(\lambda_{\min}(A_B(1))\ge-T\). Moreover \(\rho_B\le T\).
To see this, fix a radius \(R\) and take a lift of girth greater
than \(2R+1\). The ball of radius \(R\) around a vertex of a
given type is the corresponding weighted ball of the universal
cover. Indeed two distinct paths without immediate reversals from
the center of lengths at most \(R\) cannot meet at their endpoints,
since this would produce a cycle of length at most \(2R\), and an
extra edge in the ball would produce a cycle of length at most
\(2R+1\). Local bijectivity of the covering map gives the correct
edge weights.

The least eigenvalue of this ball is at least \(-T\) by restriction.
The ball is bipartite, so the largest eigenvalue is at most \(T\)
as well. Since every finitely supported vector in the universal
cover lies in such a ball for sufficiently large \(R\), the operator
norm is at most \(T\). Thus the only slack between this necessary
tree condition and the sufficient condition used in
Proposition~\ref{prop:transfer} is at the equality case. We will
have a strict inequality.

\section[The example]{Two weight classes at degree 75}\label{sec:example}

The example uses edges between two groups to make the old
eigenvalue negative, and edges within the groups to offset part of
that negative contribution at power one. A derivative of the wrong
sign is possible because the two weights decay at different rates.
We first separate the algebraic conditions from the specific
parameters.

\subsection{A four-vertex base}

Let \(k\) be a positive odd integer and \(d\) a positive integer.
Take two groups of two vertices each, and join the two vertices
within each group by \(d\) parallel edges of weight \(v>0\).
Between the groups use edges of weight \(u>v\) with multiplicities
\[
 M_k=\begin{pmatrix}
   (k+1)/2&(k-1)/2\\
   (k-1)/2&(k+1)/2
 \end{pmatrix}.
\]
Each vertex has \(k\) incidences across groups and \(d\) within.
The weighted adjacency on the four vertices is
\[
 A_B(1)=\begin{pmatrix}
      dv J_2 &u M_k\\
      u M_k &dv J_2
 \end{pmatrix},\qquad
 J_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Here \(J_2\) exchanges the two coordinates. Both \(J_2\) and \(M_k\)
preserve the line of constants and its orthogonal complement. On
the first line they have eigenvalues \(1,k\), on the second
\(-1,1\). Thus the old eigenvalues are
\begin{equation}\label{eq:old}
 dv+ku,\qquad dv-ku,\qquad -dv+u,\qquad -dv-u .
\end{equation}
In particular, if \(T=ku-dv\) satisfies \(T\ge dv+u\), then
\(-T\) is the least and its eigenvector can be taken to be
\((1,1,-1,-1)\trans\).

Suppose additionally that
\begin{equation}\label{eq:construct}
 1+kx(u)+d x(v)<T.
\end{equation}
Then \eqref{eq:normup} with \(s=1\) verifies the tree condition.
As \(ku+dv>T\), Proposition~\ref{prop:transfer} gives connected
simple \((k+d)\)-regular lifts of arbitrary required girth with
\(I+W\succeq0\). On their fiber constants taking opposite signs
on the groups, \(I+W^{\circ p}\) has eigenvalue \(1-Q(p)\), where
\[
 Q(p)=k(u/T)^p-d(v/T)^p .
\]
In particular \(Q(1)=1\), and the condition for a strictly
negative derivative of this eigenvalue is
\begin{equation}\label{eq:slope}
 TQ'(1)=dv\log(T/v)-ku\log(T/u)>0 .
\end{equation}
This condition involves only the old eigenvalue and the two edge
classes. All the choices of lift obtained above have exactly the
same function \(Q\).

\subsection{Rational parameters and strict inequalities}

Take
\[
 k=11,\qquad d=64,\qquad u=\frac{43}{125},\qquad
 v=\frac{49}{2000}.
\]
The across-group multiplicities are \(6,5\) in the first row and
\(5,6\) in the second. Thus the base has \(150\) undirected labeled
edges. In \eqref{eq:operator} one uses \(150\) independent
permutations, with their inverses for the reverse directions.
The sums of the incident weights are
\[
 ku=3.784,\qquad dv=1.568,\qquad T=2.216=\frac{277}{125}.
\]
In particular \(dv+u=1.912<T\), so the correct old eigenvalue
is the strict minimum in \eqref{eq:old}.

For the covering tree, \(x(u)<0.10691\) follows from
\(0.10691(1+0.10691)>0.344^2\), and
\(x(v)\le v^2=0.00060025\) by \eqref{eq:inverse}. Therefore
\begin{equation}\label{eq:treegap}
 \rho_B <1+11\cdot0.10691+64\cdot0.00060025
       =2.214426<2.216 .
\end{equation}
This verifies \eqref{eq:construct} without having to approximate
the minimizer in Proposition~\ref{prop:exactnorm}.

The ratios for the derivative are \(T/u=277/43\) and
\(T/v=4432/49\). By Table~\ref{tab:logs},
\[
 \begin{aligned}
 TQ'(1)&=1.568\log(4432/49)-3.784\log(277/43)\\
       &>1.568\cdot4.504-3.784\cdot1.864=0.008896 .
 \end{aligned}
\]
As \(0.004T=0.008864\), this proves \(Q'(1)>0.004\).
For every \(p\ge1\), the positive summand of \(Q''(p)\) may
be dropped to give
\[
 Q''(p)\ge -d(v/T)^p\log^2(T/v)
 \ge -\frac{1.568}{2.216}\log^2(4432/49)>-18,
\]
since \(4432/49<100\) and \(\log 10<2.4\).
Integrating twice shows
\begin{equation}\label{eq:interval}
 Q(1+t)>1+0.004t-9t^2\qquad(t>0).
\end{equation}
In particular \(Q(1+t)>1\) for every \(0<t\le1/2250\), because
\(0.004/9=1/2250\) and the inequality is strict. The desired
failure holds simultaneously on this enlarged interval for a
single input on each lift.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Section~\ref{sec:deriv} proves preservation for the stated odd
girth and degree at most \(74\). The path \(P_3\) meets every
girth requirement and has critical exponent one, so both limiting
suprema are one for \(2\le D\le74\). The degree bounds zero and
one were settled in Section~\ref{sec:background}.

For every finite prescribed girth, the parameters above satisfy
the hypotheses of Proposition~\ref{prop:transfer}. The lift is
connected and simple with degree \(11+64=75\).
Equation~\eqref{eq:interval} exhibits a negative eigenvalue at
\(p=1+1/2250\) in particular. Failure at this power forces the
critical exponent of the graph to be at least \(1+1/2250\), since
every smaller threshold would require preservation there. The
girth is arbitrary and the power is fixed. Consequently
\[
 \Fo(D)\ge\Fg(D)\ge\Fg(75)\ge 1+1/2250>1+1/2500
 \qquad(D\ge75).
\]
This proves all the assertions.
\end{proof}

\subsection{Positive definite inputs and stability}

The extremal eigenvector at power one was useful for computing the
derivative. Failure at a fixed power can also be exhibited by a
positive definite input, with a uniform choice of perturbation
over the lifts. Given \(p\in(1,1+1/2250]\), choose
\(Q(p)^{-1/p}<\alpha<1\). Then
\[
 I+\alpha W=(1-\alpha)I+\alpha(I+W)\succeq(1-\alpha)I.
\]
On the same vector of fiber constants the powered matrix has
eigenvalue \(1-\alpha^p Q(p)<0\). For a compact subinterval of
\((1,1+1/2250]\) take \(\alpha\) strictly between the maximum of
\(Q(p)^{-1/p}\) on the subinterval and one. The resulting input
works simultaneously there. A single fixed positive definite input
cannot fail along powers tending down to one, by continuity of
its least eigenvalue.

This also distinguishes two roles of the spectral margins.
The strict inequality in \eqref{eq:treegap} is used only to choose
the lift with the required old and new spectrum at the original
weights. After that choice the strict inequality in
\eqref{eq:interval} is verified on a fixed vector. No estimate of
the new eigenvalues at powers greater than one is needed.

\section[Consequences]{Consequences for the degree transition}

The proof compares graph classes using different girth hypotheses.
At degrees at most \(74\) all sufficiently large odd-girth supports
admit every real power at least one. Even cycles in their balls can
be arbitrarily numerous. The matching threshold example excludes all
short cycles, so the first departure from the bipartite value is
unchanged even when short even cycles are forbidden as well.
Equivalently, for every finite \(h>2\,000\,001\) the least maximum
degree of a graph of girth at least \(h\) with exponent greater
than one is \(75\), and the same holds with odd girth.

At higher degrees Fang's comparison problem
\cite[\S7]{FangOdd} asks for equality of the full limiting suprema.
Proposition~\ref{prop:transfer} shows one mechanism by which a
failure on a weighted quotient persists under an arbitrary ordinary
girth requirement. It requires control of the covering tree
relative to the least old eigenvalue. In the opposite direction,
Proposition~\ref{prop:repr} produces edge parameters after a
vertex-dependent change of diagonal. That change is absorbed here
by the logarithmic margin at power one. These arguments leave
the equality of the limiting suprema for \(D\ge75\) unresolved.

\subsection{Transfer of a failure with a uniform negative margin}

The two constructions can be combined to compare ordinary and odd
girth at arbitrary degree when the negative eigenvalue is bounded
away from zero. The following estimate makes the size of a possible
exception explicit.

\begin{proposition}\label{prop:comparison}
Let \(D\ge2\) and \(p>\Fg(D)\). Let \(I+W\succeq0\) have
\(\Delta(G_W)\le D\), \(\og(G_W)>2r+1\) for some integer \(r\ge3\),
and all weights strictly less than one. On the nonisolated vertices
take \(\delta_i\) from Proposition~\ref{prop:repr} at depth \(r\)
and put \(\delta_i=0\) on isolated vertices. Then
\begin{equation}\label{eq:compare}
 I+W^{\circ p}\succeq
  -\diag\big((1+4\delta_i/r)^p-1\big).
\end{equation}
In particular \(\lambda_{\min}(I+W^{\circ p})\ge 1-(1+4/r)^p\).
The last bound also holds when unit edges are present.
\end{proposition}

\begin{proof}
As \(p>\Fg(D)\), some finite \(h\ge3\) has ordinary girth
supremum strictly below \(p\). Thus every graph of maximum degree
at most \(D\) and girth at least \(h\) admits power \(p\).
It suffices to consider a connected component with a positive
edge. Use Proposition~\ref{prop:repr} and put \(d_i=1+4\delta_i/r\),
\(D_0=\diag(d_i)\). The old matrix \(D_0+W\) is positive
semidefinite as \(D_0\succeq I\).

On the universal covering tree inherit the parameters
\(y_i,x_{ij},d_i\) by projection. For an edge oriented outwards
from a root, with parent of type \(i\) and child of type \(j\),
the inequality
\[
 2w_{ij}|z_a z_b|
 \le y_i x_{ij}z_a^2+y_j(1+x_{ij})z_b^2
\]
follows from \eqref{eq:repr}. The sum of all incident coefficients
at a nonroot vertex of type \(i\) is
\(y_i(1+\sum_jx_{ij})=d_i\), and at the root it is at most
\(d_i\). Consequently the tree with normalized edge weights
\(w_{ij}/\sqrt{d_i d_j}\) has norm at most one. This follows by
substituting \(z_a/\sqrt{d_i}\) at every vertex of type \(i\) and
applying the inequality to all finitely supported vectors.

For \(0<\beta<1\), take the original component as base, with
edge weights \(\beta w_{ij}/\sqrt{d_i d_j}\). Its tree norm is
strictly below one, and its old adjacency has least eigenvalue
at least \(-1\) by congruence from \(D_0+W\succeq0\) and
scaling. Proposition~\ref{prop:transfer} with \(T=1\) supplies a
simple lift of girth at least \(h\) on which the normalized input
is positive semidefinite. Its degree bound is still \(D\).
Power \(p\) therefore preserves it. Restriction to the old subspace
and congruence by \(D_0^{p/2}\) give
\[
 D_0^p+\beta^p W^{\circ p}\succeq0 .
\]
This conclusion involves only the base, even though the lift can
depend on \(\beta\). Letting \(\beta\uparrow1\) proves
\eqref{eq:compare}. Since \(\delta_i\le1\), the stated eigenvalue
bound follows. Unit edges, if present, form isolated pairs on
which power \(p\) preserves positivity, so the same bound holds.
\end{proof}

In particular, suppose for fixed \(D,p\) a sequence of normalized
inputs with maximum degree at most \(D\) and odd girth tending to
infinity admits
\(\lambda_{\min}(I+W^{\circ p})\le-\epsilon\) for a common
\(\epsilon>0\). Then \(p\le\Fg(D)\). More directly, for any
sufficiently large depth \(r\) the perturbation in the proof above
has \((1+4/r)^p-1<\epsilon\). Before the final limiting step,
\(D_0^p+\beta^p W^{\circ p}\) still has a negative eigenvalue
for \(\beta\) sufficiently close to one. Its lift therefore gives
failure at the very same \(p\) with any prescribed finite ordinary
girth. The definition of a critical exponent allows failures with
arbitrarily small negative margins, which explains the scope of this
comparison.


\begin{thebibliography}{99}
\bibitem{Bordenave}
C. Bordenave.
A new proof of Friedman's second eigenvalue theorem and its
extension to random lifts. \arxiv{1502.04482}.
\end{thebibliography}
\end{document}